%% file: main.tex
\documentclass[11pt,a4paper]{article}

\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=239mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,tikz,fancyhdr}
\definecolor{ink}{HTML}{172F4D}
\definecolor{lagoon}{HTML}{006663}
\definecolor{rust}{HTML}{AC412A}
\usepackage[unicode=true,colorlinks=true,linkcolor=lagoon,citecolor=lagoon,urlcolor=lagoon]{hyperref}
\hypersetup{pdfauthor={Yusuke Watanabe},
 pdftitle={Entropy and Higher \unichar{"2113}\unichar{"00B2}-Betti Numbers in Local Limits of Graph Covers},
 pdfsubject={Generator supports, Schreier graphs and measured equivalence relations}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{F}
\newcommand{\R}{\mathcal R}
\newcommand{\E}{\mathcal E}
\newcommand{\X}{\mathcal X}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\law}{\mathcal L}
\newcommand{\M}{\mathcal M}
\DeclareMathOperator{\Cost}{Cost}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\im}{im}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{19}{23}\selectfont\bfseries\color{ink}
Entropy and Higher $\ell^2$-Betti Numbers\\[2pt]
in Local Limits of Graph Covers\par}
\medskip
{\large Yusuke Watanabe}
\end{center}

\begin{abstract}
Fix a connected base graph and a basis of fundamental circuits. Suppose
that circuit $i$ moves a fraction $t_i$ of the sheets in the limit, and
write $A=\sum_i t_i$. Connected covers of unbounded degree realize these
data exactly when $A\ge1$. At the maximal counting exponent $A$, on
the scale $\log(M!)$ for $M$ sheets, all higher $\ell^2$-Betti numbers
of the independently marked root-moving relation vanish.
At each $1\le c<A$ we realize every sequence in $[0,\infty]$ in degrees
two and above, with counting exponent and cost $c$ and first Betti
number $c-1$. A single reference law with any prescribed sequence
admits all these changes at every finite radius, with the entire
distribution of the rooted ball preserved at that radius.
For $c>1$ the laws can be chosen ergodic and determined by their
individual word return probabilities. Different higher sequences
then give factors with no isomorphic nonzero corners.
\end{abstract}

\input{introduction}
\input{counting}
\input{blocks}
\input{extension}
\input{layers}
\input{characters}
\input{covers}

\input{references}
\end{document}

%% file: introduction.tex
\section{The range at fixed generator supports}

Take two triangles sharing a vertex and choose one fundamental
circuit around each triangle. Suppose the first moves almost every
sheet and the second moves half the sheets. In tree coordinates the
largest possible counting exponent for a local limit is the sum
of these two proportions, $1+1/2=3/2$.
At that value the graph of the two permutations becomes a tree
almost surely upon deletion of the stationary steps. For each
$0<\eps<1/2$ we construct a reference law of exponent $3/2-\eps$
with vanishing higher $\ell^2$-Betti numbers. Keeping its exponent
and its entire radius-$100$ ball distribution, we can change the
second Betti number to $\pi$ or even to infinity. The first stays
at $1/2-\eps$. We can prescribe all higher degrees simultaneously.

\subsection{Covers and local laws}\label{sec:laws}
Let $G$ be a finite connected simple graph. Fix a spanning tree and
orient the $r=|E(G)|-|V(G)|+1$ edges outside it. Transport of sheet
labels along the tree identifies an $M$-sheeted cover with a tuple
$\sigma=(\sigma_1,\ldots,\sigma_r)\in S_M^r$. We retain the labels at
one chosen vertex of $G$. Each $\sigma_i$ is transport around a
fundamental circuit.
Every tuple gives such a cover, and connectedness is transitivity.
If labels at all vertices of $G$ are counted independently, every tuple
has $(M!)^{|V(G)|-1}$ lifts, by the arbitrary tree identifications.
Throughout we count tuples.

Draw a directed edge of colour $i$ from $v$ to $\sigma_i v$ and
root the resulting Schreier graph uniformly. Its law $\theta_\sigma$
records the component of the root. A ball $B_R$ is induced on vertices
at undirected distance at most $R$, retaining the root, colours,
directions, loops and multiple edges. A \emph{local law} is a
probability on connected rooted Schreier graphs invariant under moving
the root by each generator. Equivalently it is the law of a random
subgroup of the free group $\F_r$, with conjugation-invariant law
(an invariant random subgroup, or IRS).
Indeed the subgroup consists of the words fixing the root.
We compose maps from right to left. A law is \emph{attainable} if
$\theta_\sigma$ converges to it along some sequence of transitive
tuples with $M\to\infty$, in the topology of convergence of every
ball distribution. We denote the set of such laws by $\X_r$.
The statistics refer to sheet transport in the fixed basis. An
individual generator need not have the same support in another basis.

For a neighbourhood $U$ of $\theta$ let $N_M(U)$ count transitive
tuples with law in $U$. Define the counting exponents, also called
entropy here, by
\begin{equation}\label{eq:count}
 h^+(\theta)=\inf_{U\ni\theta}\limsup_{M\to\infty}
       \frac{\log N_M(U)}{\log(M!)},\qquad
 h^-(\theta)=\inf_{U\ni\theta}\liminf_{M\to\infty}
       \frac{\log N_M(U)}{\log(M!)} .
\end{equation}
We put $\log 0=-\infty$ and write $h$ for a common value.
This normalization records the leading term in the logarithm of a
count. For instance the probability of the same event, including
transitivity, for $r$ independent uniform permutations has the
corresponding exponents shifted by $-r$.

Give the vertices independent uniform marks in $[0,1]$. Root changes
on marked graphs define a countable probability-measure-preserving
(pmp) equivalence relation $\R_\theta$. Marks distinguish all vertices
almost surely, even when the unmarked rooted graph is transitive
under automorphisms. We call $\theta$ \emph{ergodic} if every
measurable set invariant under $\R_\theta$ has probability zero or
one. This implies ergodicity of the unmarked IRS by pulling back
invariant sets along the map that forgets the marks. Write
\[
 C(\theta)=\Cost(\R_\theta),\qquad
 \beta_j(\theta)=\beta_j^{(2)}(\R_\theta),\qquad
 t_i(\theta)=\Pr_\theta(V_i o\ne o),\qquad A=\sum_{i=1}^r t_i .
\]
Here $V_i$ is the $i$th generator and $o$ is the root. For a tree
$r=0$, so $A=0$ and $\X_0=\varnothing$ since the empty tuple is
transitive only on a singleton.
The Betti numbers refer to the measured relation. In particular the
higher ones can be positive even though the finite covers are graphs.

\subsection{Results}
The first theorem describes the boundary of the range.
In the graph obtained by deleting loops, every remaining directed
edge counts as one undirected edge. In particular a transposition
contributes two parallel edges.

\begin{mainthm}[The upper endpoint]\label{thm:upper}
A vector $t\in[0,1]^r$ occurs on $\X_r$ if and only if $A\ge1$.
For any attainable law with these supports,
\[
 \beta_0=0,\qquad
 1\le h^-\le h^+\le C\le A,\qquad 1+\beta_1\le C .
\]
Each of $h^+=A$, $C=A$ and $\beta_1=A-1$ is equivalent to
the loop-deleted graph being a tree almost surely.
Then $h^-=h^+=A$ and $\beta_j=0$ for every $j\ge2$.
For each feasible $t$ such a law exists.
\end{mainthm}

\begin{mainthm}[Realization below the endpoint]\label{thm:real}
Fix $t\in[0,1]^r$, $1\le c<A$ and a sequence
$\eta=(\eta_j)_{j\ge2}$ in $[0,\infty]$. There is a reference law
$\theta_*\in\X_r$ with
\begin{equation}\label{eq:target}
 t(\theta_*)=t,\quad h(\theta_*)=C(\theta_*)=c,\quad
 \beta_1(\theta_*)=c-1,\quad
 \beta_j(\theta_*)=\eta_j\quad(j\ge2).
\end{equation}
For each integer $R\ge0$ and each sequence $\gamma$ in the same
range, there is a law $\theta\in\X_r$ satisfying \eqref{eq:target}
with $\gamma$ in place of $\eta$, and
\[
                    \law_\theta(B_R)=\law_{\theta_*}(B_R).
\]
If $c>1$, the reference and every comparison law can be taken ergodic.
\end{mainthm}

Thus the possible first Betti numbers fill $[0,A-1]$. The fibre
over every value short of the right endpoint contains every higher
sequence. Theorem~\ref{thm:real} chooses the reference before the
radius. The comparison law may depend on the radius, since agreement
at all radii would determine the law. We do not prescribe an arbitrary
input distribution on balls. Nor do these theorems assert
$h=1+\beta_1$ for every attainable law.

At $c=1$ our construction gives a nonergodic mixture.
We leave open the existence of ergodic realizations satisfying
all the conditions of Theorem~\ref{thm:real} at this endpoint.

For $w\in\F_r$ put $q_\theta(w)=\Pr_\theta(wo=o)$. This is the
expected matrix coefficient at $\delta_o$ of the permutation
representation on the vertices. It is normalized and positive
definite, and root invariance makes it a class function. Thus it
extends linearly to a tracial state on $\C[\F_r]$. Let $\M_\theta$
be the von Neumann algebra generated by the GNS unitaries of this
state. The function $q_\theta$ records individual returns. The
local law also records the probabilities of simultaneous returns.

\begin{mainthm}[Individual returns and factors]\label{thm:factor}
For $1<c<A$, all laws in Theorem~\ref{thm:real} can be chosen
so that each is uniquely determined among all IRSs of $\F_r$ by
$q_\theta$. Each $\M_\theta$ is a $\mathrm{II}_1$ factor with a unique
Cartan subalgebra up to unitary conjugacy. For fixed $c$, two
different higher sequences give factors with no isomorphic nonzero
corners.
\end{mainthm}

For example, taking the second Betti number as a parameter gives a
continuum of pairwise stably nonisomorphic factors with the same
prescribed finite ball distribution. The invariants used to separate
them are those of their Cartan relations.

\subsection{Prior work and the role of the constraints}
Cheeger and Gromov realized prescribed sequences of positive-degree
$\ell^2$-Betti numbers by countable groups
\cite[Examples 4.2--4.3]{CG}. See also
L\"uck \cite[Theorem 9.2(3)]{Luck}, which includes infinite entries.
Free Bernoulli actions transfer these examples to measured relations
by Gaboriau's theorem \cite[Corollary 3.16]{G2}.
Our use of products of free groups for concentration in one degree is
classical. Here the number of available permutations is fixed, their
support measures can be specified separately, and the same counting
exponent is required for every sequence.

For marked groups, Pichot \cite[Theorem 1]{Pichot} proved upper
semicontinuity of the first Betti number. Fournier-Facio and Sauer
\cite[Corollary C]{FS} constructed convergent sequences of marked
hyperbolic groups with an arbitrary sequence of natural numbers in
degree two and zero in that degree at the limit. In particular exact
agreement on each fixed ball eventually occurs in their setting too.
Our limit can have any prescribed higher sequence, and every higher
degree can be changed at the same time. We work with random rooted
Schreier graphs and impose neither hyperbolicity nor a finiteness
condition on a classifying space.

For an ergodic pmp relation of finite cost, Le Ma\^{\i}tre
\cite[Theorems 1 and 11]{LM} computes the least number of
topological generators of its full group and recovers the cost
as the infimum of the sum of their support measures.
Here the vector of measures is given in advance. We allow the
relation to vary and require generation of the relation, without
requiring density in the full group.
Carderi, Gaboriau and Le Ma\^{\i}tre \cite[Theorem, p.~3]{CGL} realize
ergodic pmp relations of cost below $r$ by actions of $\F_r$ with
dense image in the full group and maximal possible support of the
associated IRS on infinite-index subgroups. This topological support
condition leaves open the numerical probabilities of the ball types.
For example, if $t_i=1$, an open set on which generator $i$ fixes the
root must have probability zero in our construction.

Dykema, Kerr and Pichot developed sofic dimension and
computed it for finitely generated treeable ergodic relations
\cite[Corollary 7.5]{DKP}. In earlier work
\cite[Theorem 5.1]{W} the author identified the unrestricted permutation
exponents with the upper and lower sofic dimensions of
$\R_\theta$. We give direct counting proofs of the bounds and
equalities needed here, including the reduction to connected covers.
The upper endpoint uses Gaboriau's minimality criterion for treeings
\cite[Proposition I.11]{G1}. The main construction concerns the
simultaneous constraints strictly below that endpoint.

\subsection{Proof outline}
Section~\ref{sec:count} proves Theorem~\ref{thm:upper}.
Section~\ref{sec:blocks} builds two-permutation actions of cost one.
One member of each pair has a large Betti number in a single degree,
the other has vanishing Betti numbers, and both agree through a chosen
radius. Countably many pairs allow a change of the whole sequence.
Section~\ref{sec:extension} adds independent permutations to obtain
ergodicity and adjust the exponent. Section~\ref{sec:layers} fits
these actions into the given supports.
Section~\ref{sec:character} recovers simultaneous return events from
individual traces and proves Theorem~\ref{thm:factor}.
Section~\ref{sec:rips} describes the Betti numbers using the
unlabelled metrics of the finite covers.

%% file: counting.tex
\section{Counting and the upper endpoint}\label{sec:count}

\subsection{Transitivity}
Call a law finitely approximable if it is a limit of finite tuple
laws with no transitivity requirement. An infinite graph here means one with infinite root component.

\begin{lemma}\label{lem:join}
For $r\ge1$, an invariant law belongs to $\X_r$ exactly when it is
finitely approximable and infinite almost surely. For such a law
both exponents in \eqref{eq:count} are unchanged by dropping
transitivity and $h^-\ge1$.
\end{lemma}

\begin{proof}
A component of size at most $K$ is detectable in a ball of radius
$K$. Its probability tends to zero for transitive tuples of
increasing size. Conversely, near an almost surely infinite law the
number of components is at most
\[
            M\Pr_{\theta_\sigma}(|\mathrm{component}|\le K)+M/K.
\]
Given $\delta>0$ this is at most $\delta M$ for a sufficiently large
$K$ and a sufficiently small neighbourhood. Choose one point of
each component and cyclically permute the images of these points
under the first generator. Each cut is on a permutation cycle,
possibly a loop, so the operation joins the components. Changing
at most $\delta M$ images affects only $O_{r,R}(\delta M)$ rooted
balls of any fixed radius $R$, by looking near the old and new ends.

For any prescribed neighbourhood $U$ we can therefore start in
a smaller $U'$ and end in $U$. The number of inputs per output
is bounded by $2^M M^{\delta M}$, recording the changed sources
and their old images. Taking either limit in $M$, then letting
$\delta$ decrease to zero, proves the comparison of exponents.
Approximants in $U'$ exist at every sufficiently large size by
repeating a fixed sufficiently good finite model and filling the
remainder with fixed points. After joining, simultaneous conjugation
gives at least $M!/M$ different tuples. Indeed a permutation
commuting with a transitive tuple is determined by its value at one
point. This proves the lower bound.
\end{proof}

\subsection{An upper bound by cost}
For a pmp relation, a graphing is a countable family of
measure-preserving partial isomorphisms generating it up to null
sets. Its cost is the sum of the measures of the domains.
The infimum over graphings is the cost of the relation.
Root changes preserve the marked law since the marks are independent
and their common distribution is independent of the graph.

\begin{lemma}\label{lem:cost}
For $\theta\in\X_r$ one has $h^+(\theta)\le C(\theta)$.
\end{lemma}

\begin{proof}
Fix $\eps>0$ and a graphing of cost below $C+\eps$. Partition
each domain into measurable pieces on which the map is a prescribed
word in the generators. This is possible by enumerating the words
and choosing the first one with the right value. It preserves the
total cost. Almost every generator step can be written as a path
in these pieces and their inverses. By increasing finite truncations
we obtain finitely many restrictions $w_j|_{D_j}$, $1\le j\le m$,
and a length bound $l$, so that the sum over the $r$ generators of
the probabilities of failure is below $\eps$.

Approximate the sets $D_j$ in measure by sets $D'_j$ determined by
a fixed finite ball and a common finite dyadic partition of
$[0,1]$ for the marks. Such cylinders generate the marked sigma
field, and the intervals give independent uniform vertex colours. There are only finitely many possible paths of length
at most $l$. A change of availability of a path requires a visit
to a changed domain at one of finitely many word translates,
including the preimage for an inverse step. By invariance we may
therefore arrange that
\[
 \sum_j\Pr(D'_j)<C+2\eps,\qquad
 \sum_i\Pr(\text{no path of length at most }l
                  \text{ reaches } V_i o)<2\eps .
\]
For the latter test, compare endpoint \emph{vertices}. This agrees
almost surely with equality of rooted marked states before
quantization because the original marks separate vertices.

Both tests are now bounded local functions of a finitely coloured
graph. On a finite tuple with uncoloured law sufficiently close to
$\theta$, independent colouring gives expected normalized counts
within $\eps$ of their limiting values. Their variances are
$O(1/M)$, since disjoint test balls use independent colours and a
fixed ball meets boundedly many others. Thus, for every sufficiently
large such tuple, some colouring makes the two counts at most
$(C+4\eps)M$ and $4\eps M$, respectively.

Record membership in each $D'_j$ at every point and, on its domain,
the image by $w_j$. Each list gives a partial injection and determines
its inverse. At each point and for each generator record a path of
length at most $l$ in the lists, or an exception and the actual
image. These data recover the tuple. Membership, path indices and
exception flags have at most $\exp(O_\eps(M))$ choices. The images
have at most $M^{(C+8\eps)M}$ choices. The infimum in
\eqref{eq:count} and then $\eps\downarrow0$ give the claim.
\end{proof}

\subsection{Counting at a tree}
The support restrictions of the generators form a graphing of
cost $A$. The following direct count will also handle nonergodic
laws.

\begin{lemma}\label{lem:match}
If $\theta\in\X_r$ is almost surely a tree after deletion of loops,
then $h^-(\theta)\ge A$.
\end{lemma}

\begin{proof}
Fix a neighbourhood specified by radius $R\ge1$ and a positive
tolerance. Take transitive models $\sigma$ on $M$ points converging
to $\theta$ for all sufficiently large $M$, using
Lemma~\ref{lem:join} and a diagonal choice. Give each vertex the
type of its original rooted $(R+1)$-ball. Leave all loops in place.
Partition the other directed edges by colour and by the ordered pair
of source and target types. For a class of size $m$ replace the
matching of its sources to its targets by any of the $m!$ bijections.
These choices are independent between classes and give distinct
tuples, still permutations in each colour. The designation of a step
as an original loop is retained during this argument.

Under uniform choices, all but a vanishing fraction of vertices have,
with probability tending to one, no collision in the exploration
through depth $R+1$ using the matched edges. Here one skips the
inverse of the arrival edge. Indeed the number of classes is fixed.
The endpoints of classes of size below $\sqrt M$, and their
$(R+1)$-neighbourhoods in the new graph, account deterministically
for $O_{r,R}(\sqrt M)$ vertices. In an exploration stopped on meeting
such a class, each fresh matching query otherwise chooses from
at least $\sqrt M-O_{r,R}(1)$ possible endpoints. Only
$O_{r,R}(1)$ would revisit an exposed vertex. This bounds the
expected fraction with a collision, and Markov's inequality suffices.

For a vertex whose original $(R+1)$-ball has no nonloop cycle,
the exploration without collisions reproduces the original $R$-ball.
In detail, a matched step in either direction still leads to the
originally specified neighbour type. At depth $s$ the assigned
type agrees, through radius $R+1-s$, with the type at the end of
the corresponding original path. Induction follows by restricting
the type to the next vertex. The original tree condition ensures
that distinct paths without immediate reversals give distinct
vertices. Stationary steps are recorded at each vertex, and one
extra level tests the edges between boundary vertices. The
fraction failing the original tree condition tends to zero.
Thus a proportion tending to one of the choices meets the tolerance.

If the class sizes are $m_b$, there are boundedly many classes and
$\sum_b m_b=(A+o(1))M$. Consequently
\[
       \log\prod_b m_b! = \Big(\sum_b m_b\Big)\log M+O_{r,R}(M).
\]
Indeed, Stirling's formula gives this error uniformly since
$m_b\log(M/m_b)\le M/e$ for $0<m_b\le M$, and empty classes
contribute zero. The unrestricted lower count gives the bound by
Lemma~\ref{lem:join}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
The case $r=0$ follows from Section~\ref{sec:laws}. For $r\ge1$ apply
Lemmas~\ref{lem:join} and~\ref{lem:cost}. The classes
are infinite, so $\beta_0=0$. Gaboriau's inequality
\cite[Corollary 3.23]{G2} gives $1+\beta_1\le C$. Thus $A\ge1$.
If $C=A$, the support graphing realizes the cost, so it is a treeing
by \cite[Proposition I.11]{G1}. Conversely a treeing realizes the
cost \cite[Theorem IV.1]{G1}. Its contractible one-dimensional
complex gives $\beta_1=A-1$ and zero in all higher degrees
\cite[Theorem 3.13 and Corollary 3.23]{G2}.
Lemma~\ref{lem:match} now gives the equivalences.

To attain the endpoint, place subsets of sizes $\lceil Mt_i\rceil$
consecutively around a circle of $M$ points, continuing from the
previous endpoint and wrapping as necessary. They cover the circle.
Independently choose one uniform cycle on each nonempty set,
fixing its complement. For large $M$ each nonempty support has
size proportional to $M$. In an exploration of any fixed depth,
a partial cycle is a union of directed paths and isolated vertices.
A fresh query chooses uniformly among available ends of the
appropriate orientation, excluding the one that would close a
proper subcycle. This follows by symmetry of the cyclic ordering
of the remaining paths. The collision probability is $O_{t,r,R}(1/M)$.
Choose deterministic tuples by taking successively larger radii
with vanishing fractions of collisions and pass to a local limit
by compactness. Every root lies on a cycle of length tending to
infinity. The limit is infinite, has supports $t$ and is a tree
after deletion of loops. Lemma~\ref{lem:join} finishes the proof.
\end{proof}

%% file: blocks.tex
\section{Two permutations and a change of higher degrees}\label{sec:blocks}

We use two facts about pmp relations. If $B$ meets almost every
class, has measure $p>0$, and the restriction is given its normalized
probability measure, then
\begin{equation}\label{eq:compress}
 \Cost(\R)-1=p\big(\Cost(\R|B)-1\big),\qquad
 \beta_j^{(2)}(\R)=p\,\beta_j^{(2)}(\R|B).
\end{equation}
These are \cite[Proposition II.6(2)]{G1} and
\cite[Theorem 5.3]{G2}. On a countable invariant partition the
invariants are the weighted sums of the normalized invariants.
For cost, restrict a graphing or take the union of graphings.
For the Betti numbers, decompose the trace of the homology
projections over the invariant pieces. In the exhaustion definition
one can first split at fixed scales, then use dominated convergence
at a fixed starting scale of bounded degree and monotone convergence
in the starting scale.

\subsection{Two laws agreeing at a prescribed radius}
Let $a,j\ge2$ be integers and put
\[
 \Lambda=(\F_a)^j,\qquad d=ja+1,\qquad
 v_{j,a}=\frac{(a-1)^j}{ja+1}.
\]
List the standard generators $g_1,\ldots,g_{d-1}$ in consecutive
groups of $a$, one for each factor, and put $g_0=1$.
On $\Lambda\times\Z/d\Z$ set
\begin{equation}\label{eq:XY}
       X(x,i)=(x,i+1),\qquad Y(x,i)=(g_i x,i).
\end{equation}
Root at $(1,i)$ with $i$ uniform. Right translations of the first
coordinate preserve both colours, so this law $U_{j,a}$ is invariant.

\begin{lemma}\label{lem:pair}
For every $L\ge1$ there is a second invariant law $V_{j,a,L}$
agreeing with $U_{j,a}$ on $B_L$, even conditional on the root layer.
Both are infinite and finitely approximable. Their cost and entropy
are one. The only nonzero Betti number of $U_{j,a}$ is
$\beta_j=v_{j,a}$, while all Betti numbers of $V_{j,a,L}$ vanish.
In both laws $X$ has period $d$, $Y$ fixes exactly layer zero and
has infinite orbits elsewhere, and $XY,XY^2$ have infinite orbits.
\end{lemma}

\begin{proof}
Take a finite quotient $\varphi$ of $\Lambda$ killing no nonidentity
element of length at most $2L+1$. In each free factor let $B$ be
the ball of radius $2L+1$ about the identity. For each generator
$s$, prescribe $x\mapsto sx$ whenever both $x$ and $sx$ lie in $B$,
and extend this partial bijection to a permutation of $B$. Its inverse
then agrees with $s^{-1}$ on every reverse step in $B$. A reduced word
of length at most $2L+1$ follows its entire path from the identity
inside $B$, so it moves the identity unless empty. Take the product
of the finite images.
Let $\chi:\Lambda\to\Z$ send every standard generator to $1$ and put
\[
       \Delta=(\varphi,\chi)(\Lambda)
                \ \subseteq\ \varphi(\Lambda)\times\Z .
\]
Use \eqref{eq:XY} on $\Delta$ with the images of the generators.
This defines $V_{j,a,L}$. Equality of endpoints of paths of length
at most $L$, and edges between such endpoints, only test relations
of length at most $2L+1$ in the group coordinate. Hence the ball
agreement holds. The map to $\Z$ shows that $Y$ has the claimed
orbits. Over $d$ steps of $XY^m$, the integer coordinate increases
by $m(d-1)$ for $m=1,2$. Finite models come from finite quotients
separating larger balls of $\Lambda$, or by reducing the integer
coordinate of $\Delta$ modulo increasingly large integers.

For either group, restrict the marked relation to layer zero,
recognized by the fixed points of $Y$. The words $X^{-i}YX^i$
read all the group generators there. Group the $d$ independent
marks over each group element into a single mark. Moving the root
and then translating its group coordinate back to the identity
gives the Bernoulli action, up to the convention for left and right
translations. This action is essentially free since the marks are
diffuse.

The Bernoulli action of $\Lambda$ has cost one. Retain all edges
of one generator $s$ of the first factor. For each generator of
the other factors retain its edges on a set of arbitrarily small
positive measure. Almost every $s$-orbit meets each such set,
since the shift by an infinite-order element mixes, as is seen
first on cylinder sets. Commuting the two generators recovers the
missing edges. Now a generator of the second factor recovers in
the same way the remaining generators of the first factor from
sets of arbitrarily small positive measure. The lower bound follows
from infinite classes. For the Betti numbers use the free action
formula \cite[Corollary 3.16]{G2}. Each free group acts on its
Cayley tree with one vertex and $a$ edges per fundamental domain.
The only harmonic chains are in degree one with dimension $a-1$.
On the product of trees, the cellular Laplacian in a multidegree
is the sum of the factor Laplacians acting on the different tensor
coordinates. The mixed terms cancel by the boundary signs. Its
kernel is the tensor product of the kernels, by positivity, and
the fundamental-domain traces multiply. Thus only degree $j$
contributes, with dimension $(a-1)^j$.

For $\Delta$, the kernel $K$ of the map to $\Z$ is finite.
Choose the least marked point in each $K$-orbit and join all
other points to it. Split these edges according to their element
of $K$ to get partial injections. A lift of $1\in\Z$ permutes
the $K$-orbits along a line. Join successive representatives.
This treeing has cost $(1-1/|K|)+1/|K|=1$, so all Betti numbers
vanish. Applying \eqref{eq:compress} with $p=1/d$ in both cases
and Theorem~\ref{thm:upper} for the entropy proves the lemma.
\end{proof}

\subsection{A reference law for all radii}
Fix $0<\alpha<1/4$. Choose a sequence $(j_n)_{n\ge1}$ visiting
every integer $j\ge2$ infinitely often. Write $p_n=\alpha 2^{-n}$.
Choose integers $a_n\ge2$ so large that, with $d'_n=j_na_n+1$
and $v_n=v_{j_n,a_n}$,
\begin{equation}\label{eq:capacity}
             d'_{n+1}>d'_n,\qquad p_n v_n\ge1 .
\end{equation}
This is possible because $v_{j,a}\to\infty$ for every fixed $j\ge2$.
Abbreviate the laws of Lemma~\ref{lem:pair} to $U_n,V_{n,L}$.

For any sequence $\xi_j\in[0,\infty]$, $j\ge2$, take
$0\le w_n\le1$ with $\sum_{n:j_n=j} w_n=\xi_j$. Use successive
terms of the indicated subsequence until the required mass is
reached, using all terms for infinity. Form the measure of mass
$\alpha$ given by
\begin{equation}\label{eq:mix}
       \sum_{n\ge1}\left(\frac{w_n}{v_n} U_n+
                  \left(p_n-\frac{w_n}{v_n}\right)V_{n,n}\right).
\end{equation}
The coefficients are nonnegative. Its contribution to the
weighted Betti numbers is exactly $\xi_j$ in degree $j\ge2$.
The period of $X$ distinguishes the indices. For a fixed index the
rooted graph recovers the marked group in layer zero. At a fixed period the two groups
are distinct since one contains a nonabelian free subgroup and the
other is virtually cyclic. Repeated copies of the same law can be
combined. Thus these are invariant pieces of the root relation.

Now keep \eqref{eq:mix} as the reference, and fix $L\ge1$. At
indices $n<L$ replace only the $U_n$ mass by $V_{n,L}$, leaving the
original $V_{n,n}$ mass in place. At $n\ge L$ choose the weights
afresh to give any new sequence, using only those tail indices.
Every degree still occurs infinitely often. All positive-degree
contributions from $n<L$ have disappeared, and the entire $B_L$
distribution is unchanged. In particular this operation can decrease
an infinite Betti number to zero. It is important here that
\eqref{eq:capacity} holds in every tail.

\subsection{Adjusting the first degree and fractional supports}
We will need $r$ auxiliary letters $S_i$ with prescribed moving
probabilities $f_i\in[0,1)$, and a number $1\le u\le2$.
Choose $\alpha$ also satisfying $\alpha<1-\max_i f_i$.
Use the alphabet $X,Y,T,S_1,\ldots,S_r$. On \eqref{eq:mix}
set $T=S_i=1$. Put $b=(u-1)/2$ and complete the probability
measure by the following two laws.
\begin{itemize}
\item With mass $b$, let $X,Y,T$ act regularly on $\F_3$.
\item With mass $1-\alpha-b$, take the line on which $Y$
acts by translation and $X=T=1$.
\end{itemize}
In each of these two parts choose $S_i=Y$ with probability
$f_i/(1-\alpha)$ and $S_i=1$ otherwise, independently across $i$.
Each choice is made once for the whole orbit. These finitely many
types are distinguished by the actions of the letters. On either
part the additional letters leave the relation unchanged.
Since $Y$ moves every point in these two parts, the resulting law
$\nu$ satisfies $\Pr_\nu(S_i o\ne o)=f_i$. Its invariants are
\begin{equation}\label{eq:nu}
 h^-(\nu)=h^+(\nu)=C(\nu)=u,\qquad
 \beta_1(\nu)=u-1,\qquad \beta_j(\nu)=\xi_j\quad(j\ge2).
\end{equation}
Each $S_i$ has only fixed points and infinite orbits.
Also $Y$ has only these two kinds of orbits and
$0<\Pr(Yo=o)=\sum_n p_n/d'_n<1$.

To justify \eqref{eq:nu}, the tree and line have costs $3$ and $1$
and first Betti numbers $2$ and $0$ before duplicating any letters.
Their finite approximability follows, for example, from the finite
quotients above. By Theorem~\ref{thm:upper}, the regular $\F_3$
law on $X,Y,T$ has exponent $3$ and the line has exponent $1$.
Adding identities or exact copies of $Y$ preserves these lower
bounds because the original tuple can be read back.

Fix a neighbourhood of $\nu$. Truncate the mixture, replacing
its tail by a line with all $S_i=1$, and choose the truncation
and then the neighbourhoods of the remaining types sufficiently
fine. For each of the resulting $K$ types of mass $p$ reserve a
disjoint fixed set of $\lfloor pM\rfloor$ labels. Fix every letter
on the fewer than $K$ labels left over. Before joining, this
preserves $T=1$ when $u=1$ and $S_i=1$ whenever $f_i=0$.
Since $\log(\lfloor pM\rfloor!)/\log(M!)\to p$, multiplying the
lower counts for all sufficiently large $M$ gives finite
approximability and
\[
             h^-(\nu)\ge 3b+(1-b)=1+2b .
\]
Here every type outside the $\F_3$ part contributes exponent one
by Lemma~\ref{lem:pair} or the line calculation.
Lemmas~\ref{lem:join} and~\ref{lem:cost} give equality.
The same argument works for the comparison measures after
\eqref{eq:mix}.

%% file: extension.tex
\section{Adding an independent permutation}\label{sec:extension}

We describe an operation on any infinite finitely approximable law
$\nu$ with a finite alphabet. Sample a rooted graph of law $\nu$,
called a block. At each vertex create one outgoing and one incoming
edge of a new colour $z$. For each unfilled end use the root of a
fresh independent block of law $\nu$. In that block the arrival
edge has already filled one end. Repeat at every unfilled end.
The resulting law is denoted by $\E\nu$. Contracting the blocks
leaves a tree, and every $z$-edge is a bridge. It is useful to assign
height zero to the first block and to increase height by one on each
positive $z$-step.

\begin{proposition}\label{prop:extend}
The law $\rho=\E\nu$ is attainable. Root change by $z$ is mixing,
both with and without independent marks. For $j\ge2$,
\begin{align}
 h^\pm(\rho)&=h^\pm(\nu)+1, &
 C(\rho)&=C(\nu)+1, \label{eq:add}\\
 \beta_1(\rho)&=\beta_1(\nu)+1, &
 \beta_j(\rho)&=\beta_j(\nu). \label{eq:bettiadd}
\end{align}
The distribution of $B_L$ under $\rho$ depends only on that of
$B_L$ under $\nu$.
\end{proposition}

\begin{proof}
Each block reached from the root has a unique entrance, the root
itself for the initial block. If the entrance is at distance $s\le L$,
the part of the block in $B_L$ is its old ball of radius $L-s$
about that entrance. Excursions across bridges cannot shorten old
paths. The induced old ball records even edges between boundary
vertices, and each $z$-edge in $B_L$ is the entrance bridge to a
new block. Thus independent old $L$-balls suffice.

To see invariance and finite approximation at once, take any
finite old tuple and add an independent uniform
permutation. In an exploration to depth $L+1$ there are a bounded
number of queries, depending only on $L$ and the alphabet. Each
fresh query, forward or inverse, gives a uniform point apart from
boundedly many previous choices. Couple it to an independent uniform
point, declaring a failure also if its old $(L+1)$-ball meets an
old ball previously sampled. The failure probability is $O_L(1/M)$,
uniformly in the old tuple, by the degree bound. This argument
samples old neighbourhoods, so two distant points in the same
finite component cause no problem. The same coupling for two
independent roots gives a variance tending to zero for each ball
frequency. Thus the joint tuple law converges in probability to
$\E\nu$ whenever the old tuple laws approach $\nu$. Invariance
passes to the limit, and Lemma~\ref{lem:join} applies since the
$z$-orbits are infinite.

More precisely, for each target neighbourhood of $\E\nu$ there is
a neighbourhood of $\nu$ such that at least half of all $M!$
choices work for every old tuple there and all large $M$.
This follows from the uniform estimate and continuity of the
finite exploration probabilities. Conversely, forgetting the
new permutation is continuous on laws and gives at most $M!$
preimages per finite tuple. Taking both limits of the unrestricted
counts and applying Lemma~\ref{lem:join} yields the entropy assertion.

Consider the bi-infinite $z$-line through the root. Cutting its edges
gives independent identically distributed rooted decorations at the
successive vertices, each consisting of its old block and all the
remaining branches. The entire graph is recovered from this
two-sided sequence. Root change by $z$ is a factor of its shift and
is mixing. Independent vertex marks may be included in the same
description.

Let $S$ be the subrelation of the marked root relation generated
by the old letters. Conditional on the root block, at each vertex
the two attached rooted branches, in order, and its own mark give
an independent decoration with a common nonatomic standard law.
The branches point away from that block, so these decorations
determine the original marked graph. A measure isomorphism from
the decoration space to the unit interval, applied at every vertex,
intertwines root changes within the block. Thus $S\cong\R_\nu$.
A nontrivial $S$-step changes the vertex within a block, so
the next $z$-edge cannot be the bridge by which the path entered.
A nonzero power of $z$ crosses successive bridges without reversal.
A reduced alternating cycle would therefore project to a nonempty
closed walk without backtracking in the tree of blocks. This is
impossible. Hence the full relation is the free product $S*\R_z$,
where $\R_z$ is generated by $z$.
The latter has cost one. Cost additivity for free products
\cite[IV.15 and IV.18]{G1} gives \eqref{eq:add}.

We give the homology argument to account for an old law with
infinitely many ergodic components and possibly infinite higher
Betti numbers. Use the dimension and exhaustion formulas of
\cite[Sections 3.1--3.3, Proposition 3.9 and Theorem 3.13]{G2}.
On each old class take the flag complex $K_m$ on the pairs at
old graph distance at most $m\ge1$. On a full class take the
disjoint union over its old blocks of these complexes and add
just the $z$-edges, with no higher faces on them, obtaining $L_m$.
All degrees are uniformly bounded at a fixed scale. The unions
over $m$ give contractible complexes, respectively a full simplex
and full simplices joined along a tree by single edges. In the
latter case every finite subcomplex is contained in a finite
tree of finite simplices.

For a filtration $K$ let $d_j(K;m,n)$ denote the measured dimension
of the closure of the image in reduced $\ell^2$-homology from
scale $m$ to scale $n\ge m$. The invariant is obtained as
\begin{equation}\label{eq:exhaust}
                \lim_{m\to\infty}\lim_{n\to\infty} d_j(K;m,n).
\end{equation}
The direct sum of the old chain systems over the blocks has the
same dimensions for block-diagonal projections as the original
system over $S$. Indeed, to integrate the diagonal of such a
projection, assign each simplex to its least vertex in a Borel
ordering of the states. At the root exactly the old simplices
assigned to it are counted, with the same diagonal entries in
either system. This applies also to kernels and closed images
of the old maps.

In degrees $j\ge2$ the chain maps and cycle conditions use only
old faces. In particular $\partial_2$ has zero component on the
new edges. Thus $d_j(L;m,n)=d_j(K;m,n)$ in these degrees.
In degree one the new oriented edge per vertex increases the
chain dimension by one. At every scale the closed range of
$\partial_1$ has dimension one on both sides, since all the
corresponding components are infinite and connected, and a
square-summable function constant on each is zero. The cycle
dimension therefore increases by one. The kernel from the cycles
at stage $m$ to reduced homology at stage $n$ is
\[
        \ker\partial_{1,m}\ \cap\
                 \overline{\im\partial_{2,n}}.
\]
It is supported on old edges and has exactly its old dimension.
Subtracting at these finite scales gives
$d_1(L;m,n)=d_1(K;m,n)+1$. Now \eqref{eq:exhaust} proves
\eqref{eq:bettiadd} without subtracting infinite dimensions.
\end{proof}

%% file: layers.tex
\section{Realizing the prescribed supports}\label{sec:layers}

We prove Theorem~\ref{thm:real}. Letters with $t_i=0$ can be
omitted and restored as identities. They introduce no cost, and
the lower counts keep them exactly fixed. Relabel the remaining
letters from $1$ to $r$. There are at least two, since $A>1$.

\subsection{Choosing the layers}
Choose a large integer $D$. Set
\begin{equation}\label{eq:parameters}
 \begin{split}
 m_i&=\lfloor Dt_i\rfloor,\qquad f_i=Dt_i-m_i,\\
 k&=\max\{0,\lceil D(c-1)\rceil-1\},\qquad
 u=1+D(c-1)-k .
 \end{split}
\end{equation}
Then $1\le u\le2$. For $c>1$ take $D$ so large that $k\ge1$.
For $c=1$ we have $k=0$ and $u=1$.

Take $D$ layers with a distinguished central layer, numbered $0$.
Each letter $V_i$ will rotate a cycle of $d_i$ layers. The cycles
share only the centre and exhaust the layers. Require
\begin{equation}\label{eq:degrees}
 2\le d_i\le m_i-1,\qquad d_2\ge3,\qquad
 \sum_i d_i=D+r-1 .
\end{equation}
Every upper bound tends to infinity and their sum is
$DA+O_r(1)$. Hence for large $D$ the required sum lies between
the sums of the lower and upper bounds, so the integers exist.
A visit to any other layer by $V_i$ will stay within it. Among
the $D-d_i$ such positions choose $b_i=m_i-d_i$ for maps moving
every vertex, called full positions, and one more position if
$f_i>0$ for a map of support $f_i$. This fits since
$m_i+\one_{\{f_i>0\}}\le D$. The remaining positions carry the
identity. Since $c<A$ and $k=D(c-1)+O(1)$, all sufficiently
large $D$ provide enough full positions. Indeed,
\begin{equation}\label{eq:room}
       \sum_i b_i=\sum_i m_i-(D+r-1)
                 =D(A-1)+O_r(1)\ \ge\ k+3+r .
\end{equation}

We use the order illustrated in Figure~\ref{fig:layers} to read
the centre from traces in Section~\ref{sec:character}. On the cycle of $V_2$, just after
layer $0$, place
$\min(b_1,d_2-1-\one_{\{f_1>0\}})$ consecutive full positions of
$V_1$, followed by its fractional position if present. There is
at least one full position here. Any remaining full positions
of $V_1$ fit outside both cycles, since in this case all $d_2-1$
available positions on the second cycle have been used.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \node[circle,fill=ink,text=white,inner sep=3.2pt] (o) at (0,0) {$0$};
 \foreach \name/\a/\b/\labeltext in
   {a/-1.65/1.0/1,b/-3.35/0/2,c/-1.65/-1.0/3,
    d/1.4/1.05/4,e/3.3/.72/5,f/3.3/-.72/6,g/1.4/-1.05/7}{
  \node[draw=ink,circle,minimum size=6mm,inner sep=1pt] (\name) at (\a,\b) {$\labeltext$};}
 \draw[->,line width=1pt,lagoon] (o) -- (a);
 \draw[->,line width=1pt,lagoon] (a) -- (b);
 \draw[->,line width=1pt,lagoon] (b) -- (c);
 \draw[->,line width=1pt,lagoon] (c) -- (o);
 \draw[->,line width=1pt,rust] (o) -- (d);
 \draw[->,line width=1pt,rust] (d) -- (e);
 \draw[->,line width=1pt,rust] (e) -- (f);
 \draw[->,line width=1pt,rust] (f) -- (g);
 \draw[->,line width=1pt,rust] (g) -- (o);
 \node[lagoon] at (-1.7,0) {$V_1$};
 \node[rust] at (1.85,0) {$V_2$};
 \node[lagoon,above=2pt] at (d.north) {full};
 \node[lagoon,right=2pt] at (e.east) {full};
 \node[lagoon,right=2pt] at (f.east) {fractional};
 \node[lagoon,below=2pt] at (g.south) {identity};
\end{tikzpicture}
\caption{Two cycles sharing the central layer. The labels on the
right specify the action of $V_1$ inside the layers of the $V_2$
cycle. In this illustration $D=8$, $d_1=4$, $d_2=5$ and
$t_1=(6+f_1)/8$. It illustrates the placement rule alone.
The full construction takes $D$ large enough for \eqref{eq:room}.}
\label{fig:layers}
\end{figure}

\subsection{Placing the old letters}
Use the law $\nu$ of Section~\ref{sec:blocks} with the above $f_i,u$
and $\xi_j=D\eta_j$. Write $\rho=\E^k\nu$. By
Proposition~\ref{prop:extend},
\begin{equation}\label{eq:rho}
        h(\rho)=C(\rho)=u+k,\qquad
        \beta_1(\rho)=u+k-1,\qquad \beta_j(\rho)=D\eta_j
                   \quad(j\ge2).
\end{equation}
For $k\ge1$ let $z$ be the last added generator. As a list of
maps for the full positions take
\[
                 z,\qquad sz \quad(s\text{ any other letter of }\rho).
\]
There are $k+3+r$ entries. Each raises the last height by one,
so all orbits are infinite. The list recovers every old letter
since $s=(sz)z^{-1}$.

For $k=0$ there is no free group part of mass $b$ and $T=1$.
Use $XY,XY^2$ for the full positions. They have infinite orbits
by Lemma~\ref{lem:pair} and by inspection on the line.
The word $(XY)^{-1}(XY^2)$ recovers $Y$, then $X$ is recovered.
The $S_i$ are read separately below.

Place each listed map at least once using \eqref{eq:room} and
fill the unused full positions with the first map in the list.
Use $S_i$ at the fractional position of $V_i$ if present.
When $f_i=0$, $S_i$ is the identity. On the layer cycle of $V_i$
only the layer changes. Start with the root of $\rho$ and an
independent uniform layer. The maps preserve this law by layer
permutation and invariance under the within-layer words.
The resulting rooted graph law $\theta_*$ has
\[
             t_i(\theta_*)=(d_i+b_i+f_i)/D=t_i .
\]

\subsection{Recovering the centre and counting assignments}
The centre is the unique layer where at least two generators
have a finite period strictly greater than one. All within-layer
actions have only fixed points and infinite orbits. A noncentral
layer is identifiable by its unique cycle and its directed
distance from the centre. To read a position, start at the centre,
move along a cycle to its layer, apply the indicated letter and
return by the inverse layer change. These words recover the
entire old tuple on the centre. Conversely, every step has the
specified layer change and old action, so the rooted graph on
all layers is recovered from that tuple and the root layer.

In the marked relation, restriction to the centre therefore gives
$\R_\rho$ after normalization, by grouping the $D$ independent marks
over each old point. The centre has measure $1/D$ and meets every
class. Equations \eqref{eq:compress} and \eqref{eq:rho} give
\[
 C(\theta_*)=1+\frac{u+k-1}{D}=c,\qquad
 \beta_1(\theta_*)=c-1,\qquad \beta_j(\theta_*)=\eta_j\quad(j\ge2).
\]
For $k\ge1$ the old law is ergodic by the last independent
permutation, also with marks. The restriction and hence the
whole relation are ergodic. For $c=1$ there is no independent
extension. On the centre the distinct $X$-periods $d'_n$ in
\eqref{eq:mix} still distinguish invariant sets of positive
measure. Their saturations show that this law is not ergodic.

For $M=Dn+l$, $0\le l<D$, reserve the last $l$ labels as fixed
points. Encode an old tuple on $n$ points by assigning the first
$Dn$ labels to the $D$ layers over those points, with central
labels in increasing order. There are $(Dn)!/n!$ assignments.
The output together with the set of central labels recovers the
assignment by following the cycles, and the old tuple by reading
the positions. This works even with accidental short periods in
the finite models. For $k=0$ we use the lower counts imposing the
exact identities specified after \eqref{eq:nu}. The extra set of
central labels costs at most $2^{Dn}$ choices.

Each output neighbourhood is reached from a sufficiently small
input neighbourhood since one step reads at most three letters.
This proves finite approximability, and infinitude follows from
recovery on the centre. In the unrestricted count the old tuples
contribute at least $(u+k)/D$ to the lower exponent, since their
exponent is $u+k$ by \eqref{eq:rho} and
$\log(n!)/\log((Dn+l)!)\to1/D$. Including the assignments gives
\[
 h^-(\theta_*)\ \ge\
  \lim_{n\to\infty}\frac{\log((Dn)!/n!)-Dn\log 2}{\log((Dn+l)!)}
              +\frac{u+k}{D}
       =1-\frac1D+\frac{u+k}{D}=c .
\]
Here $D$ is fixed and the limit is uniform over the bounded
remainder $l$. Lemmas~\ref{lem:join} and~\ref{lem:cost} prove
attainability with both exponents equal to $c$.

\subsection{Keeping the ball distribution}
Fix all choices above before choosing $R$. Given $R$ and $\gamma$,
apply the replacement after \eqref{eq:mix} with $L=3(R+1)$ and new
target $D\gamma_j$. It leaves the full distribution of the old
$L$-ball unchanged, including the extra letters. Each independent
extension preserves this agreement by Proposition~\ref{prop:extend}.
Starting in a specified layer, the old ball contains all the paths
needed to test endpoints and edges of the new $R$-ball. Average
over the same uniform layer. This proves the required equality
of distributions, and all preceding computations hold for the new
sequence. This completes the proof of Theorem~\ref{thm:real}.
\hfill$\square$

\subsection{The two triangles}
For the example in the introduction take $t=(1,1/2)$ and $c=5/4$.
A concrete choice is
\[
 \begin{array}{c|c|c|c|c|c}
 D & (m_1,m_2)&(d_1,d_2)&(b_1,b_2)& k & u\\ \hline
 32 & (32,16)&(20,13)&(12,3)&7&2
 \end{array}
\]
Here $b_i$ denotes the number of full positions of $V_i$.
The two cycles occupy $20+13-1=32$ layers. There are $15$
full positions for $12$ listed maps and no fractional positions.
Use $\alpha=1/8$. Setting all $w_n=0$ gives a reference with
vanishing higher sequence. To change only degree two to $\pi$
while keeping the radius-$100$ distribution, use indices $n\ge303$
with $j_n=2$. Give the first $100$ such indices weight $w_n=1$,
the next weight $32\pi-100$, and all others zero. The total
second-degree contribution before compression is $32\pi$.
The first Betti number stays $(2+7-1)/32=1/4$ throughout.
The prescribed probabilities are exact in the limit. No finite
model is required to have an irrational proportion of vertices.

%% file: characters.tex
\section{Recovering a law from individual returns}\label{sec:character}

Assume $1<c<A$, so $k\ge1$, and use either a reference or a
comparison law from Section~\ref{sec:layers}. We first describe a
criterion for separating joint return events. The only extra
randomness needed to apply it will come from the last added
permutation.

\subsection{Diagonal tests}
On a rooted Schreier graph let $U_g\delta_x=\delta_{gx}$ on the
square-summable functions on its vertices. Integrate these
representations against the graph law, with trace given by the
expected diagonal entry at the root. On the algebra generated by
the $U_g$ this is the GNS trace with $\tau(U_g)=q_\theta(g)$.
One can work inside the algebra of the independently marked
relation. In its classwise representation vertices are distinct
states and the trace is faithful \cite[Proposition 2.11 and Definition 2.12]{Manzoor}.
A diagonal test is multiplication by an indicator at vertices.
For example, if $g$ has only fixed points and infinite orbits,
the spectral projection $\one_{\{1\}}(U_g)$ is exactly the
fixed-point test. Invariance on an infinite orbit would require
a constant square-summable function on it. The orbit condition
itself follows from the individual identities
$q_\theta(g^m)=q_\theta(g)$ for every $m\ge1$, since a finite orbit
of length $m>1$ contributes to the difference.

\begin{lemma}\label{lem:separate}
Suppose a countable collection of projections $P_i$ in $\M_\theta$
is diagonal on graphs of law $\theta$, and remains diagonal under
the canonical tracial identification for any law with the same
$q_\theta$. Suppose the tests $U_g^*P_iU_g$, over all $g,i$,
separate all vertices almost surely for $\theta$. Then the law is
determined by $q_\theta$. The projections onto the actual fixed
points of every word belong to $\M_\theta$.
\end{lemma}

\begin{proof}
Equality of individual traces identifies the generated tracial
algebras with their named unitaries by the GNS construction. For
a word $w$, form the projection
\[
   E_w=\bigwedge_{P\in\{U_g^*P_iU_g\}_{g,i}}
           \big[1-(P-U_w^* P U_w)^2\big].
\]
All projections in the meet are diagonal. It tests whether a
vertex and its image under $w$ give the same values for all
translated tests. Thus on the original graphs it is precisely
$\one_{\Fix(w)}$. On any competing graphs it dominates the true
fixed-point projection. But its trace transfers and equals
$q_\theta(w)$, already the trace of the latter. Hence they agree
almost surely. The traces of finite products of these projections
and their complements give all joint return and nonreturn
probabilities. These determine all balls, since $go=ho$ is the
return of $h^{-1}g$.
\end{proof}

\subsection{A separating sequence in the old graph}
In the law $\rho=\E^k\nu$ let $z$ be the last added letter and
use the original letter $Y$. For a vertex $x$ consider the binary
sequence
\begin{equation}\label{eq:bits}
              \big(\one_{\{Yz^n x=z^n x\}}\big)_{n\ge0}.
\end{equation}
Its entries are independent at a random root and have common
success probability $\sum_n p_n/d'_n\in(0,1)$, by the independent
blocks at the last extension. In particular they are almost
surely not eventually periodic.

\begin{lemma}\label{lem:bits}
Almost surely \eqref{eq:bits} distinguishes every two distinct
vertices of the old graph.
\end{lemma}

\begin{proof}
It suffices by invariance and countability to compare the root
$x$ and $y=wx$ for a fixed word $w$. If they are distinct on the
same $z$-line, equality would imply eventual periodicity. For the
other case reveal the blocks visited in reading $w$ at the last
extension. These form a finite connected subtree $\mathcal F$.
Leave the unused branches unexposed. Each positive $z$-ray visits
blocks of strictly increasing height, so it exits $\mathcal F$ in
finite time. In a tree the only way back would be to recross the
exit bridge, which would decrease the height. A common exit bridge
would put $x,y$ on the same $z$-line. Distinct exits lead to
disjoint branches. Conditional on the exploration through the exits,
the subsequent blocks are fresh independent samples. Thus the two
tails are independent nonconstant Bernoulli sequences, which
agree at all sufficiently large equal indices with probability zero.
\end{proof}

\subsection{Locating the centre by traces}
Return to the $r$ letters in the final graph, writing $V_i$ also
for their unitaries. Define
\begin{equation}\label{eq:centre}
       Q=1-\one_{\{1\}}(V_1^{d_1}),\qquad
       E=(1-Q)V_2^{-1}QV_2 .
\end{equation}
The orbits of $V_1^{d_1}$ have size one or infinity, so $Q$ is
diagonal with value one exactly on the infinite orbits.
On the $V_2$ cycle, starting at the centre, this test is zero,
then one on a nonempty consecutive string, then zero if any layers
remain. The possible fractional position can only change the
last index of the string. Since the fractional position of $V_1$,
if present, lies on the $V_2$ cycle, $Q$ is constant on each layer
outside that cycle and $V_2$ preserves each such layer. Thus $E$ is precisely
the test for the centre. The same formula gives a diagonal
projection for any competing law with the same individual
traces, since the orbit condition for $V_1^{d_1}$ transfers.

Let $y_0,z_0$ be fixed words reading $Y,z$ on the centre, as in
Section~\ref{sec:layers}. Their unitaries preserve $E$, and
this identity transfers.

The second test is
\[
               P=E\,\one_{\{1\}}(U_{y_0}|_{E})\,E ,
\]
where the spectral projection in the corner is extended by zero.
Within the centre $y_0$ has only fixed points and infinite orbits.
The same holds on the competing side by the trace identities
$\tau(EU_{y_0}^m)=\tau(EU_{y_0})$, $m\ge1$. Hence $P$ is a
diagonal test on both sides.

The translates of $E$ distinguish all layers, since the images
of the centre by the specified cycle powers are precisely the
different layers. Within any layer, first return to the centre by
a fixed cycle power, then apply $z_0^n$ and test $P$.
Lemma~\ref{lem:bits} gives separation. Lemma~\ref{lem:separate}
now proves uniqueness among all IRSs. If some deleted generators
are restored, their trace one forces them to act identically.
This proves the first part of Theorem~\ref{thm:factor}.

\subsection{The unmarked relation}
Write $\Omega^0_\theta$ for the probability space of unmarked
rooted graphs of law $\theta$ and $\R^0_\theta$ for root change
on it. The separating tests are intrinsic to the graph. Thus
distinct vertices of almost every graph give distinct unmarked
rooted states, or equivalently almost every stabilizer is
self-normalizing.

Forgetting the marks therefore maps almost every marked class
bijectively onto its unmarked class. Both class Hilbert spaces
identify with $\ell^2(V(\Gamma))$ for the same graph $\Gamma$.
Pulling back diagonal functions and keeping the word shifts
unchanged gives a normal trace-preserving embedding
\[
                    L(\R^0_\theta)\hookrightarrow L(\R_\theta).
\]
Indeed, finite sums of diagonal multiples of shifts act by the
same matrices on corresponding classes. Their root traces agree
after integration, so the map extends by the tracial GNS
construction to the von Neumann closures.

Inside this copy of $L(\R^0_\theta)$ the word shifts generate
$\M_\theta$. By Lemma~\ref{lem:separate} their algebra contains
every $E_w=\one_{\Fix(w)}$. These are unmarked diagonal functions
and generate $L^\infty(\Omega^0_\theta)$, since the stabilizer
specifies the rooted graph. Every partial isomorphism of the
relation is piecewise a word, so the diagonal and the shifts
generate the full relation algebra. We obtain
\begin{equation}\label{eq:factor}
      \M_\theta=L(\R^0_\theta)
        \ \cong\ M_D(\C)\,\overline\otimes\,L(\R^0_\rho).
\end{equation}
Indeed the unmarked graph also recovers the centre and the old
graph. The cycles identify all layers over it, giving the product
with the full relation on $D$ points.

For clarity, the Betti numbers of the unmarked relation in
\eqref{eq:factor} agree here with those of the marked one.
Write $\rho=\E\mu$ with $\mu=\E^{k-1}\nu$. In the unmarked
space $\Omega^0_\rho$ let $S^0$ be the subrelation generated by
the letters of $\mu$ and $\R_z^0$ the one generated by $z$.
The decorations in the proof of Proposition~\ref{prop:extend}
are now pairs of branches without a vertex mark. Their common
law is still nonatomic, since along the positive ray inside the
outgoing branch one reads an independent nonconstant binary
sequence as in \eqref{eq:bits}. They are independent over the
vertices of the root block conditional on that block. Encoding
each decoration as a single uniform mark gives $S^0\cong\R_\mu$.
The bridge argument, applied to the two subrelations on the
same space $\Omega^0_\rho$, gives
\[
                      \R^0_\rho=S^0 * \R^0_z .
\]
Both subrelations have infinite classes almost surely. The
homology calculation of Proposition~\ref{prop:extend} thus gives
the same Betti numbers for $\R^0_\rho$ and $\R_\rho$. Compressing
both final relations to their centres of measure $1/D$ gives the
claimed agreement in every degree.

The $z$-shift is mixing. Hence $\R^0_\rho$ is ergodic, and its
algebra is a $\mathrm{II}_1$ factor. Vaes's theorem
\cite[Corollary B]{Vaes} gives uniqueness of the diagonal Cartan
up to unitary conjugacy, since the two free factors have classes
of size at least three and at least two, respectively.

\subsection{Corners and separation}
We recall the passage of Cartan uniqueness through corners in a
$\mathrm{II}_1$ factor $N$. For a Cartan $B$ in $N$, equal-trace
projections in $B$ can be matched by a partial isometry normalizing
$B$ on its support. Indeed take a maximal disjoint family of
restrictions of normalizing unitaries between them. If both
remainders are nonzero some normalizer connects nonzero parts,
since the normalizers generate the factor. This also shows that
$pB$ is Cartan in $pNp$ for $0\ne p\in B$, by completing the
compressions of normalizers on the remaining projections.

Conversely a Cartan of $pNp$ extends to one of $N$. Partition
$1-p$ into finitely many projections of trace at most $\tau(p)$.
Transport subcorners of the given diffuse Cartan onto each by
partial isometries, and take their direct sum with the original.
It is maximal abelian on each piece and contains the partition
projections. The normalizers in $pNp$ and the exchanges of
the transported pieces with their originals generate all matrix
blocks. This proves regularity. If two Cartans are conjugate on
equal-trace nonzero pieces by a partial isometry, partition the
unit in each into equally many pieces of equal trace small enough
to fit inside the matched pieces. Match each pair through a
subpiece of the given identification by the first observation.
Summing gives a unitary. Thus uniqueness in a full corner implies
uniqueness in the factor. Uniqueness in the factor implies it in
every corner by extension, conjugacy and matching the two images
of the corner projection within the resulting Cartan.

Apply this to \eqref{eq:factor}. If nonzero corners for two laws
are isomorphic, move their projections into the respective
diagonals by unitary conjugacy. Cartan uniqueness allows the
isomorphism to be adjusted to preserve the compressed diagonals.
Each corner with its diagonal is the Cartan pair of the restricted
relation with normalized measure. By Feldman and Moore
\cite[Theorem 1]{FM} this pair determines the relation up to
isomorphism. The isomorphism preserves the normalized traces of
the factors and hence the normalized measures on the diagonals.
See also \cite[Section 1]{PV} and \cite[Definition 2.12]{Manzoor}.

By the product description in \eqref{eq:factor}, $\R^0_\theta$
is ergodic. The support of each nonzero diagonal projection
therefore has conull saturation in its relation. Write $\tau_1,\tau_2$
for the traces of the two projections. Applying \eqref{eq:compress}
to the restricted relations in degree one gives
\[
                       (c-1)/\tau_1=(c-1)/\tau_2.
\]
Since $c>1$, we get $\tau_1=\tau_2$. Applying the same formula in every
higher degree forces equality of the two sequences, completing
Theorem~\ref{thm:factor}. \hfill$\square$

%% file: covers.tex
\section{Reading the higher degrees on finite covers}\label{sec:rips}

The invariants that distinguish the laws have a description using
only finite graph distances. We record the normalization, since
the entropy counts sheets and the usual graph limit formula counts
vertices. The following is the cover version of the two-scale
formula of Carderi, Gaboriau and de la Salle
\cite[p.~9, Theorem 5.15, Corollary 5.17 and Lemma 5.20]{CGS}.
We include the argument passing to ordinary limits.

Let $H_M$ be connected $M$-sheeted covers of $G$ whose tuple laws
converge to $\theta$ as $M\to\infty$, possibly along a subsequence
of degrees. Write
$K_a(H_M)$ for the Vietoris--Rips complex in the graph metric,
so a finite vertex set spans a simplex if its diameter is at most
$a$. For positive integers $a\le b$ let
\[
 P_j(H_M;a,b)=\dim_{\mathbb Q}\im\big(
 H_j(K_a(H_M);\mathbb Q)\longrightarrow H_j(K_b(H_M);\mathbb Q)
 \big).
\]

\begin{proposition}\label{prop:rips}
For every $j\ge0$ the graph metrics and sheet counts alone
determine $\beta_j(\theta)$. More precisely,
\begin{equation}\label{eq:finite}
  \beta_j(\theta)=
       \lim_{a\to\infty}\lim_{b\to\infty}\lim_{M\to\infty}
                \frac{P_j(H_M;a,b)}{M}.
\end{equation}
\end{proposition}

\begin{proof}
For $j=0$, connectedness gives $P_0(H_M;a,b)=1$ for $1\le a\le b$,
and $\beta_0(\theta)=0$ by Theorem~\ref{thm:upper}. Assume $j\ge1$.

Put $v=|V(G)|$. Over each marked sheet vertex place a copy of the
spanning tree and connect copies using the generators. One uniform
mark may be split into $v$ independent uniform marks by a measure
isomorphism. Keep the projection to $G$ and take an independent
uniform vertex of $G$ for the new root. This gives a relation
$\widehat\R$ with the limiting cover metric on each class. Over
one fixed vertex of $G$ it restricts to $\R_\theta$, so
$\beta_j(\theta)=v\beta_j^{(2)}(\widehat\R)$ by
\eqref{eq:compress}. At fixed scale the Rips complexes have
uniformly bounded degrees. Their union in each class is the full
simplex, so \eqref{eq:exhaust} applies.

For fixed $a,b$, write $\partial^a,\partial^b$ for the boundaries
and $p$ for projection from $j$-chains at scale $b$ onto those
at scale $a$. The dimension of the closed homology image is
\begin{equation}\label{eq:kernels}
 \dim\ker\partial_j^a+\dim\ker\partial_{j+1}^b
                    -\dim\ker((1-p)\partial_{j+1}^b).
\end{equation}
Indeed, subtract from the cycles at scale $a$ the intersection
with the closed boundary space at scale $b$. The dimension of
this intersection is the dimension of the closed boundary space
minus the dimension of its closed image under $1-p$. This gives
\eqref{eq:kernels} by dimension additivity. The same computation
in finite dimensions gives $P_j$, since ranks of rational matrices
are unchanged over $\C$.

For each of the three matrices $T$ take the spectral measure of
$T^*T$ with trace divided by $vM$ on finite covers. Both the total
mass and the spectral radius are bounded uniformly, say by $B\ge2$.
Every moment converges to the corresponding moment for
$\widehat\R$. Indeed split a simplex's diagonal contribution
equally among its vertices. The resulting quantity at a vertex
is local and independent of the choice of orientations, and its
average is the measured trace in the limit. A fixed cover ball
uses only a bounded tuple ball. Polynomial approximation gives
weak convergence.

The mass at zero converges as well. In the oriented simplex bases
the boundary matrices are integral and $1-p$ is diagonal with
entries zero or one. Thus even $(1-p)\partial_{j+1}^b$ is integral.
For each $T$ the product of the nonzero eigenvalues of $T^*T$ is
at least one, by the first nonzero coefficient of its characteristic
polynomial. For $0<\eps<1$ this bounds the mass of $(0,\eps]$ by
$B\log B/|\log\eps|$. On $[0,B]$ the continuous $[0,1]$-valued
cutoff $x\mapsto\max\{1-x/\eps,0\}$ has integral within this
bound of the mass at zero, uniformly in $M$. Apply weak convergence
for fixed $\eps$ and then dominated convergence for the limiting
measure as $\eps\downarrow0$.
This proves convergence in \eqref{eq:kernels} with
normalization $vM$. Taking the two scales in the order of
\eqref{eq:exhaust} and multiplying by $v$ proves \eqref{eq:finite}.
\end{proof}

Thus a single finite observation radius can miss the entire
higher sequence, even though a sequence of finite covers recovers
that sequence by \eqref{eq:finite}. Our argument leaves open the comparison of $h^-$ with
$1+\beta_1$ for arbitrary attainable laws. A separate
problem is to determine which laws with positive higher Betti
numbers can maximize a weighted count of covers. For thermodynamic
weights this requires comparing pressures as well as counting
exponents.

%% file: main.bbl
\clearpage
\begin{thebibliography}{99}
\raggedright
\item[]\hspace*{-\leftmargin}\emph{When both versions are listed,
page and theorem numbers refer to the cited arXiv version.}

\bibitem{CGL}
A. Carderi, D. Gaboriau and F. Le Ma\^{\i}tre,
\emph{On dense totipotent free subgroups in full groups},
\href{https://doi.org/10.2140/gt.2023.27.2297}{Geom. Topol. \textbf{27} (2023), 2297--2318}.
\arxiv{2009.03080v3}.

\bibitem{CGS}
A. Carderi, D. Gaboriau and M. de la Salle,
\emph{Non-standard limits of graphs and some orbit equivalence
invariants},
\href{https://doi.org/10.5802/ahl.102}{Ann. H. Lebesgue \textbf{4} (2021), 1235--1293}.
\arxiv{1812.00704v3}.

\bibitem{CG}
J. Cheeger and M. Gromov,
\href{https://www.ihes.fr/~gromov/wp-content/uploads/2018/08/549.pdf}{\emph{$L_2$-cohomology and group cohomology}},
Topology \textbf{25} (1986), 189--215.

\bibitem{DKP}
K. Dykema, D. Kerr and M. Pichot,
\emph{Orbit equivalence and sofic approximation},
\arxiv{1102.2556v2} (2011).

\bibitem{FM}
J. Feldman and C. C. Moore,
\emph{Ergodic equivalence relations, cohomology, and von Neumann
algebras. II},
\href{https://doi.org/10.1090/S0002-9947-1977-0578730-2}{Trans. Amer. Math. Soc. \textbf{234} (1977), 325--359}.

\bibitem{FS}
F. Fournier-Facio and R. Sauer,
\emph{Kazhdan groups of dimension $16$ with prescribed second
$\ell^2$-Betti number}, \arxiv{2601.00074v2} (2026).

\bibitem{G1}
D. Gaboriau,
\href{https://perso.ens-lyon.fr/gaboriau/Travaux-Publi/Cout/Cout.pdf}{\emph{Co\^ut des relations d'\'equivalence et des groupes}},
Invent. Math. \textbf{139} (2000), 41--98.

\bibitem{G2}
D. Gaboriau,
\href{https://perso.ens-lyon.fr/gaboriau/Travaux-Publi/Cohom-L2-rel/Cohom-L2.pdf}{\emph{Invariants $\ell^2$ de relations d'\'equivalence et de groupes}},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{95} (2002), 93--150.

\bibitem{LM}
F. Le Ma\^{\i}tre,
\href{https://doi.org/10.1007/s00222-014-0503-6}{\emph{The number of topological generators for full groups of ergodic equivalence relations}},
Invent. Math. \textbf{198} (2014), 261--268.
\arxiv{1302.2589v2}.

\bibitem{Luck}
W. L\"uck,
\emph{Dimension theory of arbitrary modules over finite von Neumann
algebras and applications to $L^2$-Betti numbers},
\arxiv{dg-ga/9707011v1} (1997).
See also \emph{Dimension theory of arbitrary modules over finite
von Neumann algebras and $L^2$-Betti numbers}, I and II,
J. Reine Angew. Math.
\href{https://doi.org/10.1515/crll.1998.015}{\textbf{495} (1998), 135--162}
and \href{https://doi.org/10.1515/crll.1998.031}{\textbf{496} (1998), 213--236}.

\bibitem{Manzoor}
A. Manzoor,
\emph{There is an equivalence relation whose von Neumann algebra
is not Connes embeddable},
\href{https://doi.org/10.1017/S0010437X26103431}{Compos. Math. \textbf{162} (2026), 1851--1868}.
\arxiv{2502.06697v2}.

\bibitem{Pichot}
M. Pichot,
\href{https://ems.press/journals/cmh/articles/1145}{\emph{Semi-continuity of the first $\ell^2$-Betti number on the space of finitely generated groups}},
Comment. Math. Helv. \textbf{81} (2006), 643--652.

\bibitem{PV}
S. Popa and S. Vaes,
\emph{Unique Cartan decomposition for $\mathrm{II}_1$ factors arising
from arbitrary actions of hyperbolic groups},
\href{https://doi.org/10.1515/crelle-2012-0104}{J. Reine Angew. Math. \textbf{694} (2014), 215--239}.
\arxiv{1201.2824v3}.

\bibitem{Vaes}
S. Vaes,
\emph{Normalizers inside amalgamated free product von Neumann algebras},
\href{https://doi.org/10.4171/PRIMS/147}{Publ. Res. Inst. Math. Sci. \textbf{50} (2014), 695--721}.
\arxiv{1305.3225v1}.

\bibitem{W}
Y. Watanabe,
\emph{Equivalent large deviation problems for Lee--Yang zeros and
local statistics of random cubic graphs},
\href{https://hexagonmath.org/2612.06346v1}{Hexagon 2612.06346v1} (2026).

\end{thebibliography}
